\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amssymb,microtype}
\usepackage[a4paper,textwidth=6.50in,textheight=10.18in,centering]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newcommand{\R}{\mathbb R}
\newtheorem{conjecture}{Conjecture}
\newtheorem{corollary}[conjecture]{Corollary}
\newtheorem{lemma}[conjecture]{Lemma}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}

\title{A short proof of Soltan's conjecture}
\author{Alexander Polyanskii}
\address{Alexander Polyanskii, Emory University, Atlanta, GA, USA}
\date{}

\begin{document}
\begin{abstract}
We prove the following conjecture of V.~Soltan. If a convex body
$K\subset\R^d$ is covered by finitely many of its homothets
$t_i+\lambda_i K$, where $0<\lambda_i<1$, then $\sum_i\lambda_i\ge d$.
\end{abstract}
\maketitle
\thispagestyle{empty}
\vspace{-0.7\baselineskip}

In 1990, V.~Soltan posed the following conjecture
(see \cite[Section~3.2, Conjecture~2]{BMP}).

\begin{conjecture}\label{conj}
Let $K\subset\R^d$ be a convex body. If $K\subseteq\bigcup_{i=1}^m(t_i+\lambda_i K)$,
where $t_i\in\R^d$ and $0<\lambda_i<1$, then~$\sum_{i=1}^m\lambda_i\ge d$.
\end{conjecture}

\noindent
The bound is sharp for every simplex $K$. Let $v_1,\ldots,v_{d+1}$ be its
vertices and choose $0<\lambda_i<1$ with $\sum_{i=1}^{d+1}\lambda_i=d$.
The homothet $(1-\lambda_i)v_i+\lambda_i K$ consists of the points of $K$
whose $i$th barycentric coordinate is at least $1-\lambda_i$. Since both the barycentric coordinates and
the numbers $1-\lambda_i$ sum to one, the $d+1$ homothets cover $K$.

V.~Soltan and \'E.~V\'as\'arhelyi~\cite{SV} proved the conjecture for
$d=2$ and for $m=d+1$, and A.~Glazyrin~\cite{ball} proved it for Euclidean
balls. In general, M.~Nasz\'odi~\cite{N} obtained the lower bound
$(1-o(1))d$ as $d\to\infty$. Glazyrin~\cite[Theorem~4]{G} later obtained
$d-(\ln d)^2$ for $d\ge3$.

For negative homothets, G.~Ambrus~\cite[Theorem~3]{Ambrus} proved that
if a $d$-simplex $K$ is covered by the sets $t_i-\lambda_i K$ with
$\lambda_i\ge0$, then $\sum_i\lambda_i\ge d$.

\section{Proof of Conjecture~\ref{conj}}

Fix a covering as in Conjecture~\ref{conj}. We call a subset of $K$ \emph{small} if
it is contained in a translate of $\lambda K$ for some $0<\lambda<1$.
This translate need not be one of the given homothets. Let $C$ be the
set of points of $K$ that belong to at least $d$ of the homothets
$t_i+\lambda_i K$ (see Figure~\ref{fig:cover}).

\definecolor{ink}{HTML}{132839}
\definecolor{water}{HTML}{006E77}
\definecolor{copper}{HTML}{96232D}
\definecolor{gold}{HTML}{A96B00}
\definecolor{lav}{HTML}{363BA4}
\definecolor{slate}{HTML}{4B6271}

\newcommand{\bodypath}{%
  (1,0) .. controls (1,.73) and (.73,1) .. (0,1)
  .. controls (-.65,1) and (-1,.65) .. (-1,0)
  .. controls (-1,-.76) and (-.76,-1) .. (0,-1)
  .. controls (.68,-1) and (1,-.68) .. (1,0) -- cycle}
\newcommand{\copydata}{%
  \coordinate (T1) at (-.9,.5);  \coordinate (T2) at (.4,.5);
  \coordinate (T3) at (-.4,-.5); \coordinate (T4) at (.9,-.5);}
\newcommand{\cutcopy}[1]{%
 \clip[shift={(T#1)},scale=.8] \bodypath;}
\newcommand{\coverpicture}[1]{%
\begin{tikzpicture}[x=1.87cm,y=1.50cm,xslant=.19,
  copy1/.style={dash pattern=on 6pt off 2.25pt on 0pt off 2.25pt},
  copy2/.style={dash pattern=on 3.6pt off 2.4pt},
  copy3/.style={dash pattern=on 0pt off 2.35pt,line width=1.1pt},
  copy4/.style={solid}]
  \copydata
  \ifnum#1=1
    \foreach \i/\tone in {1/water,2/copper,3/lav,4/gold}{
      \fill[\tone!12,shift={(T\i)},scale=.8] \bodypath;
    }
    \begin{scope}
      \clip \bodypath;
      \fill[white] \bodypath;
      \foreach \i/\tone in {1/water,2/copper,3/lav,4/gold}{
        \fill[\tone,opacity=.18,shift={(T\i)},scale=.8] \bodypath;
      }
    \end{scope}
    \foreach \i/\tone in {1/water,2/copper,3/lav,4/gold}{
      \draw[\tone,line width=.95pt,line cap=round,copy\i,shift={(T\i)},scale=.8] \bodypath;
    }
    \foreach \i/\tone/\x/\y in {1/water/-1.32/.64,2/copper/.98/.87,3/lav/-.98/-.87,4/gold/1.32/-.64}{
      \node[\tone!70!black,font=\small] at (\x,\y) {$\i$};
    }
  \else
    \begin{scope}
      \clip \bodypath;
      \foreach \i/\j in {1/2,1/3,1/4,2/3,2/4,3/4}{
        \begin{scope}
          \cutcopy{\i}\cutcopy{\j}
          \fill[water!72] \bodypath;
        \end{scope}
      }
    \end{scope}
    \foreach \i in {1,...,4}{
      \draw[slate!58!black,line width=.48pt,shift={(T\i)},scale=.8] \bodypath;
    }
    \node[black] at (-.74,0) {$C$};
  \fi
  \draw[ink,line width=1.35pt] \bodypath;
  \node[ink] at (.42,.71) {$K$};
\end{tikzpicture}}

\begin{figure}[!ht]
\centering
\coverpicture{1}\hspace{.06\linewidth}\coverpicture{2}
\caption{For $d=2$, the shading on the right shows $C$, the part of $K$
covered at least twice.}\label{fig:cover}
\end{figure}

\begin{corollary}[of the Alexandrov width theorem]\label{large}
Some connected component of $C$ is not small.
\end{corollary}

\begin{lemma}\label{sum}
Let $A\subset\R^d$ be a connected closed set and let $A_1,\ldots,A_m$
be nonempty closed subsets of $A$. If each point of $A$ belongs to at
least $k$ of these sets, then $A_1+\cdots+A_m$
contains a translate of $kA$.
\end{lemma}

Now, we are ready to prove Conjecture~\ref{conj}. Choose a component $A$ of $C$ as in Corollary~\ref{large}. Renumber the
homothets so that precisely the first $s$ meet $A$. Their intersections
with $A$ cover $A$ at least $d$ times. By Lemma~\ref{sum}, for some $z\in\R^d$,
\begin{align*}
 z+dA &\subseteq \bigl(A\cap(t_1+\lambda_1K)\bigr)+\cdots+
                  \bigl(A\cap(t_s+\lambda_sK)\bigr)\\
      &\subseteq (t_1+\lambda_1K)+\cdots+(t_s+\lambda_sK)=(t_1+\cdots+t_s)+(\lambda_1+\cdots+\lambda_s)K,
\end{align*}
where the equality follows from the convexity of $K$.
Since $A$ is not small, $\lambda_1+\cdots+\lambda_m\ge
\lambda_1+\cdots+\lambda_s\ge d$.

\section{Proofs of the auxiliary statements}

To prove Corollary~\ref{large}, we use the following result
(see \cite[proof of Theorem~6.2]{Karasev}).

\begin{lemma}[Alexandrov width theorem]\label{alexandrov}
Let $K\subset\R^d$ be a convex body. If small closed sets
$F_1,\ldots,F_m\subseteq K$ cover $K$, then some point of $K$ belongs
to at least $d+1$ of them.
\end{lemma}

\heading{Proof of Lemma~\ref{alexandrov}}
Suppose that no $d+1$ of the sets $F_i$ have a common point. Since the
$F_i$ are small, choose vectors $v_i$ such that $F_i+v_i\subset\operatorname{int}K$.
By perturbing the $v_i$ slightly, we may assume that any $d$ or fewer
of them are linearly independent. By compactness, we may enlarge the $F_i$
to relatively open sets $U_i$ in $K$ so that $U_i+v_i\subset K$ and
still no $d+1$ of the $U_i$ have a common point.

Let $(\varphi_i)_{i=1}^m$ be a partition of unity subordinate to this open cover.
By convexity, $x\mapsto\sum_{i=1}^m\varphi_i(x){(x+v_i)}$ maps $K$ into
itself. By Brouwer's fixed point theorem, it has a fixed point $x$.
Then $\sum_{i=1}^m\varphi_i(x)v_i=0$.
Since at most $d$ coefficients are positive and their sum is one,
this contradicts our choice of the $v_i$.\hfill$\square$

\heading{Proof of Corollary~\ref{large}}
Suppose that all components of $C$ are small.
The compact convex sets
\[
 K\cap\bigcap\nolimits_{i\in I}(t_i+\lambda_i K),\qquad
 I\subseteq\{1,\ldots,m\},\quad |I|=d,
\]
have union $C$. Thus $C$ has finitely many connected components $C_1,\ldots,C_r$, all compact.
For sufficiently small $\varepsilon>0$, their closed $\varepsilon$-neighborhoods
$\widetilde C_1,\ldots,\widetilde C_r$ in $K$ are pairwise disjoint and small.
Indeed, distinct components are a positive distance apart, and a homothet
of ratio less than one containing $C_j$ can be enlarged slightly about
an interior point, keeping its ratio below one.

Let $K'$ be the closure of $K\setminus(\widetilde C_1\sqcup\cdots\sqcup\widetilde C_r)$.
Then $K'\cap C=\varnothing$, and the small closed sets
\[
 \widetilde C_1,\ldots,\widetilde C_r,\qquad
 K'\cap(t_1+\lambda_1K),\ldots,K'\cap(t_m+\lambda_mK)
\]
cover $K$. By Lemma~\ref{alexandrov}, some point $x$ belongs to at least $d+1$
of these sets. Since the $\widetilde C_j$ are pairwise disjoint, $x$ belongs
to at least $d$ of the sets $K'\cap(t_i+\lambda_i K)$. Thus $x\in K'\cap C$, a contradiction.\hfill$\square$

\heading{Proof of Lemma~\ref{sum}}
We may renumber $A_1,\ldots,A_m$ so that each $A_i$, $i\ge2$, meets
$A_1\cup\cdots\cup A_{i-1}$. Choose $A_1$ arbitrarily. Once $A_1,\ldots,A_{i-1}$
have been chosen, their union and the union of the remaining sets are
nonempty closed sets covering $A$. By connectedness, these unions meet,
so we can choose $A_i$ as required.

By Dyson's sum inclusion \cite[Lemma~5.2]{TV}, for any two sets $X,Y\subset\R^d$ we have
\[
 (X\cup Y)+(X\cap Y)\subseteq X+Y.
\]
In view of this inclusion, let us replace $A_1,\ldots,A_m$ by nonempty
closed sets $B_1,\ldots,B_m\subseteq A$ such that
\[
 B_1=A,\qquad B_1+\cdots+B_m\subseteq A_1+\cdots+A_m,
\]
and $B_2,\ldots,B_m$ cover each point of $A$ at least $k-1$ times.

To this end, for $i=2,\ldots,m$, we successively replace
$A_1\cup\cdots\cup A_{i-1}$ and $A_i$ by their union
$A_1\cup\cdots\cup A_i$ and their intersection
\[
 B_i=(A_1\cup\cdots\cup A_{i-1})\cap A_i
     =(A_1\cap A_i)\cup\cdots\cup(A_{i-1}\cap A_i).
\]
We keep $B_i$ and use the union at the next step. The final union is
$B_1=A$. Each $B_i$ is closed and, by our choice of the order, nonempty.
The desired inclusion follows by applying Dyson's inclusion at each step.

Now let $x\in A$ and choose $k$ sets $A_{i_1},\ldots,A_{i_k}$ containing
$x$, where $i_1<\cdots<i_k$. For $j=2,\ldots,k$, we have
\[
 x\in (A_{i_1}\cap\cdots\cap A_{i_{j-1}})\cap A_{i_j}
   \subseteq (A_1\cup\cdots\cup A_{i_j-1})\cap A_{i_j}=B_{i_j}.
\]
Thus $x$ belongs to at least $k-1$ of the sets $B_2,\ldots,B_m$.

Set $B_1=A$ aside. If $k>1$, repeat the argument for $B_2,\ldots,B_m$,
renumbering them if necessary. In this way we obtain $k$ copies of $A$
and $m-k$ nonempty sets. Choose one point from each of the latter sets.
Let $z$ be the sum of the chosen points, with $z=0$ if $m=k$. Then $z+kA\subseteq A_1+\cdots+A_m$.\hfill$\square$

\heading{Funding}
The author is partially supported by NSF grant DMS-2349045.

\heading{Disclosure of use of AI}
ChatGPT assisted with the proof, the exposition and the figure. The author's contribution was limited to minor revisions of the text.

\end{document}